\documentclass[11pt]{article}
\usepackage[a4paper,margin=23.5mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,graphicx}
\usepackage[hidelinks]{hyperref}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\id}{\operatorname{Id}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\F}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{D_b}
\newcommand{\qed}{\hfill\rule{5pt}{5pt}}
\newcommand{\proof}{\par\noindent\textbf{Proof.}\ }
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Polynomial Cancellation for Tensor Crossings\\[4pt] via Multispecies Fermions\par}
\medskip
{\large Ching-Ling Hsu}\\[3pt]
Department of Physics, Chung Yuan Christian University, Taoyuan, Taiwan\\
{\small \href{https://orcid.org/0000-0002-6600-3808}{ORCID 0000-0002-6600-3808}\quad
\href{mailto:chsu@cycu.edu.tw}{chsu@cycu.edu.tw}}\\[5pt]
{\small 22 December 2026}
\end{center}
\begin{abstract}
We decompose the crossing of two identity wires on $d$ labels into two integer tensors of low matrix rank on different cuts. Let $R$ be the larger rank and $K$ the sum of their Frobenius norms divided by the norm of the target. For every fixed $0<\varepsilon<2-\sqrt2$ and sufficiently large $d$, we obtain $R\le d^{\sqrt2+\varepsilon}$ with $K\le d^{1000/\sqrt\varepsilon}$. The construction combines multiple fermion species in a single coefficient extraction. Varying the species count lowers the energy cutoff while retaining two summands. For $n=\log_2 d\ge20^4$ we also obtain $\log_2 R\le\sqrt2\,n+101\sqrt n$ and $\log_2 K\le50n^{5/4}$. Whether polynomial cancellation suffices at width $d^{\sqrt2+o(1)}$ remains open here.
\end{abstract}
\noindent{\small\textbf{Keywords.} Tensor networks, flattening rank, free fermions, cancellation.}

\section{The cost of a crossing}
Two independent labels are to be copied to opposite corners of a square. Each adjacent cut sees a full-rank permutation matrix. If one may add tensors factored across different cuts, can both internal dimensions be reduced without using summands much larger than their sum? The size matters because errors in the summands can be amplified by cancellation. If each summand has relative Frobenius error at most $\eta$, the triangle inequality bounds the relative error in their sum by $\eta K$, with $K$ defined below.

Let $T_{ijkl}=\delta_{ik}\delta_{jl}$ on $[d]^4$, and write $n=\log_2 d$ throughout (not necessarily an integer). For a splitting $T=U+V$ define
\[
 R=\max\{\rk U_{ij\mid kl},\rk V_{il\mid jk}\},\qquad
 K=\frac{\F{U}+\F{V}}{d}.
\]
The width $R$ has exponent $\log_d R$. We call $K$ the cancellation cost and an upper limit on $K$ a budget. Integral means entrywise in $\Z$, with ranks taken over $\mathbb C$. Figure~\ref{cuts} illustrates the two designated cuts $ij\mid kl$ and $il\mid jk$.
Both designated flattenings of $T$ are permutation matrices. On the first cut, nuclear norm duality gives
\[
 |\langle T,U\rangle|\le\|T\|_{\rm op}\|U\|_*
 \le\sqrt{\rk U_{ij\mid kl}}\,\F U .
\]
Apply the same argument to $V$ on the other cut and use $\F T=d$ to get
\begin{equation}\label{trace}
 d^2\le\sqrt R\,(\F U+\F V),\qquad K\ge d/\sqrt R .
\end{equation}
\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\corners}{\put(8,48){$i$}\put(68,48){$j$}\put(68,0){$k$}\put(8,0){$l$}}
\begin{picture}(306,76)
\put(0,18){\begin{picture}(80,56)\corners
\put(18,4){\rotatebox{45}{\rule{62pt}{0.8pt}}}
\put(18,48){\rotatebox{-45}{\rule{62pt}{0.8pt}}}\end{picture}}
\put(113,18){\begin{picture}(80,56)\corners
\put(4,43){\framebox(74,14){}}\put(4,-4){\framebox(74,14){}}
\put(41,10){\rule{0.8pt}{33pt}}\end{picture}}
\put(226,18){\begin{picture}(80,56)\corners
\put(4,-4){\framebox(14,61){}}\put(64,-4){\framebox(14,61){}}
\put(18,26){\rule{46pt}{0.8pt}}\end{picture}}
\put(0,0){\makebox(80,10){$T$}}
\put(113,0){\makebox(80,10){$U:\ ij\mid kl$}}
\put(226,0){\makebox(80,10){$V:\ il\mid jk$}}
\put(94,40){$=$}\put(205,40){$+$}
\end{picture}
\caption{Left, the crossing has no vertex at the intersection. Each box on the right groups two external indices. The line between the boxes carries a factorization index of size at most $R$.}\label{cuts}
\end{figure}
\subsection{Prior work and contribution}

The two-cut construction originates in Appendix B of \cite{anthropic}. Khoruzhii \cite{kh} gives an integral fermionic construction. The algorithmic claim of \cite{anthropic} is not used here. We adapt the equal-cutoff, zero-shift case of the shifted identity in \cite[Theorem 4.1]{oai}. The preprint \cite[Corollary 6.2]{oai} identifies $\sqrt2$ as the optimal unrestricted exponent via its Euclidean asymptotic-spectrum lower bound. Our interpretation of this number as a sharp threshold relies on that result. The upper bounds proved below do not use the converse.

For $d=2^n$ with integral $n$, Pei \cite[Sections 1--3 and 12]{pei} gives optimal width $\Theta(d^2/B^2)$ under a budget $K\le B$ for $1\le B\le(8/5)^{n/4}$. This reaches the exponent $2-\frac12\log_2(8/5)\simeq1.661$. Our result provides polynomial budgets for all fixed exponents between $\sqrt2$ and that value, without determining the optimal budget. For exact splittings Pei's denominator (the Frobenius norm after partial transposition) equals $\F T=d$, since partial transposition only permutes entries.

For comparison, order the legs as $(i,j,l,k)$. Sheshadri \cite[Definition N.22(i), Theorem N.27(i)]{sh} gives a norm reduction for arbitrary four-tensors. For input rank bounds $r,r'\ge1$ on $12\mid34$ and $13\mid24$, the new rank bounds are
\[
 (1+2(r')^3)r,\qquad r'(2+\lfloor\log_2 r\rfloor).
\]
The second summand has Frobenius norm at most $r'\sqrt{(r+1)d^3}\,\|T\|_{\rm op}$, and the first has norm at most this quantity plus $\F T$. Here $\|T\|_{\rm op}$ is the largest singular value across $12\mid34$, equal to one for our permutation matrix. At $r=r'=d^{\sqrt2+o(1)}$ the first rank bound exceeds $d^2$. For the shifted bounds in \cite[Theorem 4.1]{oai} with $t=u=1$, the input exponents $x=\sqrt{2+\delta}$ and $y=\sqrt{2-\delta}$ satisfy $x^2+y^2=4$. The exponent of the first bound is $x+3y\ge\sqrt{x^2+y^2}=2$. Thus the guarantee alone does not yield a subquadratic width on this curve.

\paragraph{Contribution.} We combine several species before extracting a single coefficient and bound the sizes of the resulting complete summands uniformly in the species count. This complements the rank constructions in \cite{kh,oai} and extends polynomial-budget feasibility toward $\sqrt2$. We compare upper bounds only. A single species gives $\log_2 K=O(n^2)$ by our estimates, which do not rule out a better single-species analysis.

\section{A uniform tradeoff}
\begin{thm}\label{main}
Let $d$ be an integer, $n=\log_2 d\ge256$ and $1\le b\le n/10$ an integer. There is an integral splitting with
\[
 \log_2 R\le \sqrt2\,n+50(\sqrt n+b^2/n),\qquad
 \log_2 K\le 50n^2/b.
\]
\end{thm}
\begin{cor}\label{cor}
For each fixed $0<\varepsilon<2-\sqrt2$ and all integers $d$ with $n=\log_2 d\ge(100/\varepsilon)^2$, one may take $R\le d^{\sqrt2+\varepsilon}$ and $K\le d^{1000/\sqrt\varepsilon}$. Alternatively, for $n\ge20^4$, one may take $\log_2 R\le\sqrt2\,n+101\sqrt n$ and $\log_2 K\le50n^{5/4}$.
\end{cor}
\proof For the first claim, $n\ge(100/\varepsilon)^2$ implies $n\ge256$ and $\sqrt\varepsilon\,n/10>1$. Set $b=\lfloor\sqrt\varepsilon\,n/10\rfloor$. Then $\sqrt\varepsilon\,n/20\le b\le n/10$. Each width error in Theorem~\ref{main} is at most $\varepsilon n/2$, and $50n^2/b\le1000n/\sqrt\varepsilon$.

For the second claim put $m=n^{3/4}$ and $b=\lceil m\rceil$. Since $n^{1/4}\ge20$, we have $m\ge8000$ and $b\le 2m\le n/10$. Keeping the rounding error in the width estimate gives
\[
 \frac{b^2}{n}\le (1+1/m)^2\sqrt n\le\frac{51}{50}\sqrt n.
\]
Thus $50(\sqrt n+b^2/n)\le101\sqrt n$, while $b\ge m$ gives $50n^2/b\le50n^{5/4}$.\qed

The range ends at $\varepsilon=2-\sqrt2$ because $U=T,V=0$ then suffices. For smaller $\varepsilon$, \eqref{trace} gives the lower exponent $1-(\sqrt2+\varepsilon)/2$. We do not know if the divergence of the upper exponent as $\varepsilon\downarrow0$ is necessary. The bounds are asymptotic in scope. Even ignoring $50b^2/n$, the width estimate in Theorem~\ref{main} can certify $R<d^\alpha$ for $\alpha>\sqrt2$ only if $n>(50/(\alpha-\sqrt2))^2$. This necessary threshold is about $7286$ for $\alpha=2$ and $41060$ for $\alpha=2-\frac12\log_2(8/5)$. Section~\ref{energy} proves Theorem~\ref{main} from the finite construction. The underlying scale is $\ln D_b(H)\sim 2\sqrt{AbH}$ with $A=\pi^2/12$ for fixed $b$ and large $H$, where $D_b(H)$ counts states of energy at most $H$ (Section~\ref{finite-sec}). Doubling the energy in the intermediate space accounts for the factor $\sqrt2$.

\section{One coefficient for all species}\label{finite-sec}
A mode $(a,i)$ has species $1\le a\le b$, level $i\in\Z_{\ge0}$ and energy $i+1/2$. A state is a finite set $I$ of modes, with $h(I)=\sum_{(a,i)\in I}(i+1/2)$. Let $\D(H)$ count states of energy at most $H$, including the vacuum. We use a single pair of variables for all species. Tensoring independent two-term splittings would introduce mixed cuts, with different species grouped on different sides.
\begin{lem}\label{finite}
For integers $H,b\ge1$ and $1\le d\le\D(H)-1$ there is an integral splitting with
\[
 R\le 8H^3\D(2H),\qquad K\le 2d\,2^{34H}\D(H)\D(2H).
\]
\end{lem}
\proof The next four subsections prove the lemma. Order modes by level and then species. Use this order for the exterior basis, field products, and all minors. Let $c_{ai}$ be left exterior multiplication and $a_{ai}$ signed deletion. Creations anticommute among themselves, as do deletions, with $\{a_{ai},c_{ej}\}=\delta_{ae}\delta_{ij}\id$. Set
\[
 \psi_a(z)=\sum_{i\ge0}(c_{ai}z^i+a_{ai}z^{-i-1}),\qquad
 Y_I(z)={:}\prod_{(a,i)\in I}\partial_z^{(i)}\psi_a(z){:}.
\]
Here $\partial_z^{(i)}z^p=\binom pi z^{p-i}$ also for negative $p$. Normal ordering moves creations left using permutation signs only. Each coefficient $[z^p]Y_I(z)$ shifts energy by $p+h(I)$, as is seen separately for creation and deletion.

\subsection{Pairing and signs}
For $\abs I=\abs J=m\ge1$, $L=h(I)+h(J)-1$ is a nonnegative integer. The species-labelled version of \cite[Eq.~(4.1)]{oai} is
\begin{align}
 &(z-w)^L\big(Y_I(z)Y_J(w)-(-1)^{m^2}Y_J(w)Y_I(z)\big)
 = G_{IJ}\sum_{s\in\Z}z^{-s-1}w^s\id,\label{wick}\\
 &G_{IJ}=(-1)^{\binom m2+\sum_{(a,i)\in I}i}
 \det\left[\delta_{ae}\binom{i+j}{i}\right]_{(a,i)\in I,(e,j)\in J}.\notag
\end{align}
A coefficientwise proof is given in Appendix~\ref{app}. When the per-species mode counts (species populations) of $I$ and $J$ differ, each term in the determinant has a zero factor, so $G_{IJ}=0$. This permits grouping by the total cardinality alone.

\subsection{Two factorizations}
Take nonempty $I,J$ of energy at most $H$ and external states $\alpha,\beta$ of energy at most $H$. For unequal cardinalities set both terms and $G_{IJ}$ to zero. Otherwise take $[z^{-1}w^0]$ in \eqref{wick}. Write $Y_I[p]=[z^p]Y_I(z)$. The multiplier term indexed by $0\le r\le L$ gives intermediate energies
\[
 h(\beta)+h(J)-r,\qquad h(\beta)-h(J)+r,
\]
both at most $2H$, and the output has energy $h(\beta)$. Fix $m$, $u=h(J)$, $r$ and an intermediate state $\gamma$. With $p=r-L-1$ and $q=(-1)^r\binom Lr$ the two contributions are
\begin{align*}
 &q\langle\alpha|Y_I[p]|\gamma\rangle
       \langle\gamma|Y_J[-r]|\beta\rangle,\\
 &-(-1)^{m^2}q\langle\gamma|Y_I[p]|\beta\rangle
       \langle\alpha|Y_J[-r]|\gamma\rangle .
\end{align*}
Enforce $\abs I=m$ on the first factor and $\abs J=m,\ h(J)=u$ on the second. Since $L=h(I)+u-1$, both $p$ and $q$ are determined on the first side. Set the first factor to zero for $r>L$. The displayed terms have rank at most one across $(I,\alpha)\mid(J,\beta)$ and $(I,\beta)\mid(J,\alpha)$ respectively. Each of $m,u,r$ takes at most $2H$ values. No species population grouping is needed. This proves the claimed rank bounds for the two terms summing to $G_{IJ}\delta_{\alpha\beta}$.

\subsection{Integral normalization}
Let $P_{ai,ej}=\delta_{ae}\binom ij$ on modes of energy at most $H$. Write $P_m$ for its $m$th exterior power restricted on both sides to states of energy at most $H$. The binomial convolution gives $(PP^{\top})_{ai,ej}=\delta_{ae}\binom{i+j}i$. By Cauchy--Binet the block of $G$ equals $SP_mP_m^{\top}$ for a diagonal sign matrix $S$. In every nonzero minor there is an assignment lowering indices weakly within species, so no contributing intermediate set is discarded. The same closure gives $P_m^{-1}$ by restricting the exterior power of the signed Pascal inverse with entries $(-1)^{i-j}\delta_{ae}\binom ij$. Thus $G^{-1}$ is integral. Left-multiply the $I$ index by $G^{-1}$ on the full nonempty space before restricting to $d$ matching labels on each wire. The $I$ index is on the row side of both cuts. Left multiplication and subsequent restrictions cannot increase either rank.

\subsection{Size of the summands}
Between states of energy at most $2H$, the sets of deleted and created modes are subsets of input and output, each containing at most $4H$ modes. This gives at most $2^{8H}$ choices. For $m_a$ fields of species $a$, the number of assignments is at most $\prod_a m_a!$. Distinct derivative indices within each species imply
\[
 \tfrac12\sum_a m_a^2\le h(I)\le H,\qquad
 \log_2\prod_a m_a!\le\sum_a m_a^2\le 2H,
\]
using $j!\le j^j\le 2^{j^2}$ for $j\ge1$. The mode $i$, derivative $j$ coefficient has magnitude at most $2^{i+j}$, also for deletion. The mode indices sum to at most $4H$ and derivative indices to at most $H$. Hence each field matrix element has magnitude at most $2^{(8+2+5)H}=2^{15H}$. Applying this separately to both products and using $\sum_r\binom Lr\le2^{2H}$ gives the pre-inversion entry bound $2^{(15+15+2)H}\D(2H)$ for either summand.

In the absolute row sum of $P_m^{-1}$, a column set and a permutation in its minor expansion specify a unique injective assignment to the ordered rows. Dropping injectivity gives the upper bound $\prod_{(a,i)\in I}2^i\le2^H$ with no further factorial. Its transpose has maximum absolute row sum at most $\D(H)2^H$. Thus inversion adds a factor at most $\D(H)2^{2H}$. Each restricted tensor has $d^4$ entries, so $32H+2H=34H$ gives the claimed bound on $K$.\qed

\section{Choosing the energy cutoff}\label{energy}
\noindent\textbf{Proof of Theorem \ref{main}.}
Use natural logarithms here. Put $f(x)=\ln(1+e^{-x})$, $A=\int_0^\infty f(x)\,dx=\pi^2/12$ and $g(\lambda)=\sum_{i\ge0}f(\lambda(i+1/2))$. The partition function is $\exp(bg(\lambda))$. Convexity gives $g(\lambda)\le A/\lambda$ by midpoint integration. Thus
\[
 \ln\D(E)\le\lambda E+bA/\lambda,\qquad \ln\D(E)\le2\sqrt{AbE}.
\]
At $\lambda=1$, if $b\le H$, we have $\ln\D(H)\le(1+A)H$ and $\ln\D(2H)\le(2+A)H$. Combining these with Lemma~\ref{finite} and $d\le\D(H)$ gives
\[
 \log_2 K\le 1+34H+\log_2 d+\log_2\D(H)+\log_2\D(2H)\le 1+34H+(4+3A)H/\ln2\le45H .
\]
This is where we impose $b\le H$. The coefficient 34 comes from absolute sums with no use of cancellation.

For every $\lambda>0$ one has $0\le A/\lambda-g(\lambda)\le\lambda/16$. Indeed the midpoint error on an interval of length $\lambda$ is bounded by $\lambda^2/8$ times the integral of $|f''|$ there, and $\int_0^\infty f''=1/2$. Under Gibbs weights proportional to $e^{-\lambda h}$, occupations are independent Bernoulli variables. Applying the same midpoint estimate to $x/(e^x+1)$, whose integral is $A$ by parts and whose second derivative has absolute value at most $(2+x)e^{-x}$, gives the mean energy $\mu$. With $x_i=i+1/2$ we obtain
\[
 |\mu-Ab/\lambda^2|\le 3b/8,\qquad
 \sigma^2=\operatorname{Var}(h)\le b\sum_{i\ge0} x_i^2 e^{-\lambda x_i}
 \le 6b/\lambda^3\quad(0<\lambda\le1).
\]
For the variance bound, integrate over each unit interval $[i,i+1]$, using $x_i\le x+1/2$ and $e^{-\lambda x_i}\le e^{1/2}e^{-\lambda x}$. The integral of the resulting majorant is at most $e^{1/2}(2+1+1/4)/\lambda^3$. Set
\[
 t=n\ln 2+8(\sqrt n+b^2/n),\quad
 \lambda=2Ab/t,\quad \Delta=2\sigma,\quad H=\lceil\mu+\Delta\rceil.
\]
Since $8/\sqrt n+8(b/n)^2\le0.58<\ln2$, we have $n\ln2\le t\le 2n\ln2$ and $\lambda<1$. Also $\mu/b\ge(\ln2)^2/(4A(1/10)^2)-3/8>1$, so $H\ge b$. Chebyshev puts probability at least $3/4$ in $[\mu-\Delta,\mu+\Delta]$. The probability of each state there is at most $\exp(-\lambda(\mu-\Delta)-bg(\lambda))$. Consequently
\[
 \ln\D(H)\ge bg(\lambda)+\lambda(\mu-\Delta)+\ln(3/4)
 \ge t-6(\sqrt n+b^2/n).
\]
Indeed, since $2Ab/\lambda=t$, we have $bg(\lambda)+\lambda\mu\ge t-7b\lambda/16$, so the loss is at most $7b\lambda/16+\lambda\Delta+\ln(4/3)$, where $b\lambda\le 2.38\,b^2/n$ and $\lambda\Delta\le2\sqrt{6b/\lambda}\le4.51\sqrt n$. Hence $\ln\D(H)\ge\ln d+2\sqrt n$ and $\D(H)\ge d+1$.

To control the width, $\Delta\le 2\sqrt{6b/\lambda^3}\le 3.9\,n^{3/2}/b$. Thus
\[
 H\le\frac{t^2}{4Ab}+E_0,\qquad E_0=\frac{3b}{8}+\frac{3.9\,n^{3/2}}b+1.
\]
In particular $Hb/n^2\le (\ln 2)^2/A+0.00375+3.9/16+0.1/256<1$. This proves the bound on $K$. Using $\sqrt{1+x}\le1+x/2$ for $x\ge0$ gives
\begin{align*}
 \log_2\D(2H)&\le\frac{2}{\ln2}\sqrt{t^2/2+2AbE_0}\\
 &\le\frac{\sqrt2\,t}{\ln2}+\frac{2\sqrt2 A}{(\ln2)^2}\frac{bE_0}{n}\\
 &\le\sqrt2\,n+37(\sqrt n+b^2/n).
\end{align*}
For the last line use $8\sqrt2/\ln2<16.33$, $2\sqrt2 A/(\ln2)^2<4.85$ and $b/n\le0.1$. Finally $\log_2(8H^3)\le3+6\log_2 n\le4\sqrt n$ for $n\ge256$. Lemma~\ref{finite} gives the stated width bound.\qed

For $b=o(n)$, including the second choice in Corollary~\ref{cor}, we have $t\sim n\ln 2$ and $H\sim t^2/(4Ab)$. The term $34H$ is then asymptotic to $(102(\ln 2)^2/\pi^2)n^2/b\approx4.97\,n^2/b$. For fixed $\varepsilon$ the first choice instead gives $b=\Theta(n)$ and $t/n\to\ln 2+0.08\varepsilon$. The constant $1000$ uses the uniform bound $50n^2/b$ and the floor estimate above.

For completeness, at fixed $b$ take $\lambda=(1+X^{-1/8})\sqrt{Ab/X}$ as $X\to\infty$. Then $X-\mu\sim2X^{7/8}$ and $2\sigma=O(X^{3/4})$. The same probability window fits below $X$, giving $\ln\D(X)\ge bg(\lambda)+\lambda(\mu-2\sigma)+\ln(3/4)\sim2\sqrt{AbX}$, matching the upper estimate.

\section{Finite checks and limitations}
Table~\ref{exact} reports exact designated ranks $R_U=\rk U_{ij\mid kl}$, $R_V=\rk V_{il\mid jk}$, squared Frobenius norms, and the rank bound $B_R=8H^3\D(2H)$. The Python script, reference outputs and Lean files are grouped in the companion repository \href{https://github.com/chinglinghsu/tensor-crossings/tree/815f52359cf58db8ca422ee77d101e756325076c}{github.com/chinglinghsu/tensor-crossings} (commit \texttt{815f52359c}). We take all nonempty first-wire labels and the first $d$ second-wire labels in increasing binary mask order, with bit $bi+a-1$ for $(a,i)$. The script evaluates both orders, checks the two coefficient constraints even at unequal external energies, and verifies the signed Pascal factorization and its inverse. It transforms both branches independently and checks both bounds of Lemma~\ref{finite} in each case. A restricted test at $(b,H,d)=(2,2,5)$ yields ranks $(14,10)$ and squared norms $(20,13)$.
\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{rrrrrrrrrr}
\hline
$b$ & $H$ & $d$ & $d^2$ & $R_U$ & $R_V$ & $\F U^2$ & $\F V^2$ & $K$ & $B_R$\\
\hline
1&6&17&289&237&169&86050449020445&86050434400604&$1.0913\cdot10^6$&158976\\
2&1&3&9&4&3&7&6&1.6984&80\\
2&2&9&81&48&29&3858&3759&13.7137&2176\\
2&3&18&324&236&141&230584&229952&53.3180&20736\\
3&1&6&36&15&11&43&37&2.1067&160\\
3&2&19&361&205&94&19997&19752&14.8396&6272\\
4&2&35&1225&638&259&63474&63007&14.3701&15488\\
\hline
\end{tabular}
\caption{Designated ranks $R_U,R_V$ and rank bound $B_R=8H^3D_b(2H)$. Only $K$ is rounded. Four rows have $H<b$ and still satisfy the finite lemma.}\label{exact}
\end{table}

In all seven rows $B_R>d^2$. These tests verify the algebra but cannot demonstrate a nontrivial rank guarantee from the lemma. The unequal powers $z^{-1}w^0$ distinguish the two orders, so equal ranks are not required. The observed ordering $R_U>R_V$ is empirical. The rows do not compare optimal costs at fixed resources.

For $b=1,2,3,4$, the first positive integer $H$ with $B_R<(\D(H)-1)^2$ is respectively $474,180,99,64$. These counts use coefficients through degree $4H$ of $\prod_{i\ge0}(1+x^{2i+1})^b$, summed through degrees $2H$ and $4H$. For example, $b=4,H=64$ gives $d=309690208953$ and $B_R/d^2\approx0.935$ (width exponent $\approx1.997$). Only the state counts are computed at this scale.

\paragraph{One-shot interpretation.} Suppose a controlled operation prepares either normalized summand and returns all work registers to the same state. For nonzero summands, prepare and postselect the same control state with amplitudes proportional to $\sqrt{\F U},\sqrt{\F V}$ (compare \cite{cw}). The unnormalized accepted vector is $T/(\F U+\F V)$, so the success probability is $K^{-2}$. Independent restarts take $K^2$ trials on average. This count excludes preparation costs. With coherent access to the preparation, its inverse and the requisite reflections, amplitude amplification can reduce the query cost to $O(K)$ \cite{amp}. Even polynomial cost in $d$ can be exponential in $n$.

At width $2^{\sqrt2 n+O(\sqrt n)}$, \eqref{trace} requires $\log_2 K\ge (1-1/\sqrt2)n-O(\sqrt n)$. Whether $O(n)$ suffices at width $2^{\sqrt2 n+o(n)}$ remains unresolved here.

\paragraph{Scope of formal verification.} Given the grouped expansion, coefficient bounds and analytic inputs, Lean~4 provides conditional checks of the number of outer products after normalization and restriction, the sum of squared entries, and the parameter inequalities in Section~\ref{energy} and Corollary~\ref{cor}. The fermionic identity and the analytic estimates remain outside the formalization.

\appendix
\section{The coefficient identity}\label{app}
We detail the Wick expansion to make the signs and the role of the species explicit. For background on the formalism see \cite{kac}.
\begin{lem}\label{match}
For two normal products of $m$ odd fields in each block, the product is the sum over all partial matchings between the blocks. A matched pair contributes the scalar contraction $\{\phi^-(z),\chi^+(w)\}$ of the deletion part of the earlier field with the creation part of the later one. Place the pairs first, in any common order with earlier member first, followed by the unpaired fields in their original order inside one normal product. Multiply by the sign of this permutation of the original list.
\end{lem}
\proof First truncate the modes and expand each field into either a creation or a deletion term, retaining the sign of normal ordering inside each block. Only a deletion in the first block and a creation in the second can contract. Consider the last remaining first-block deletion $D$ followed by the list of second-block creations $B_1,\ldots,B_j$. Repeated use of the canonical relations gives
\[
 D B_1\cdots B_j=(-1)^j B_1\cdots B_jD+
 \sum_{\nu=1}^j(-1)^{\nu-1}\{D,B_\nu\}
 B_1\cdots\widehat B_\nu\cdots B_j .
\]
The first term leaves $D$ unmatched. Each other term chooses its unique partner and removes both endpoints. Induction on the number of first-block deletions, starting with none, therefore gives each eligible matching once. Every sign is the parity of the exchanges just performed. Moving an adjacent contracted pair past any field takes two exchanges. Composing with the initial normal-ordering signs and the normal-ordering sign of the remaining list gives the permutation stated above. Summing the creation and deletion choices proves the expansion for truncated fields.\qed

\paragraph{Passage to formal series.} Fix external states and a coefficient after multiplication by $(z-w)^L$. For each multiplier monomial the intermediate energy is fixed and only finitely many states contribute. On the expanded side each unmatched normal product has a Laurent polynomial matrix element, since deletions come from the input and creations from the output. In each contraction the mode index is nonnegative and contributes to the later variable with exponent equal to that index minus a fixed derivative order. Its sum over contracted pairs is thus fixed for each remaining monomial. Only finitely many tuples contribute. We pass to the coefficientwise limit in each order before comparing rational kernels.
\paragraph{Proof of \eqref{wick}.} Taking the two divided derivatives of the expansion of $1/(z-w)$ in $w/z$ gives the elementary contraction kernel
\[
 \delta_{ae}\partial_z^{(i)}\partial_w^{(j)}(z-w)^{-1}
 =\delta_{ae}(-1)^i\binom{i+j}{i}(z-w)^{-i-j-1}.
\]
Reversing the pair gives the negative kernel expanded in $z/w$.
For a matching of $k$ pairs, fix a common order of the pairs and of the unmatched fields. The sign is the permutation sign for listing the paired fields first, each pair in block order, followed by the unmatched fields in the chosen normal product. Indeed bringing the partners together gives this sign, since moving an adjacent pair past a field is even. Reversing the blocks changes this permutation sign by $(-1)^{m^2+k}$, accounting for the block exchange and $k$ within-pair reversals. With the kernel signs and the explicit block sign the ratio is $(-1)^{m^2+k+k+m^2}=1$ before subtraction.

For $k<m$ the unmatched modes have total energy at least one. The pole order is at most $L$, so the two expansions agree after multiplication. For $k=m$ the order is $L+1$. Interleaving the lists takes $\binom m2$ exchanges and summing over partner permutations gives the determinant. The two expansions of $1/(z-w)$ differ by the sum in \eqref{wick}. If species counts differ, every determinant term contains a zero factor. This proves \eqref{wick}.\qed

\section*{AI use}
OpenAI ChatGPT and Codex assisted extensively with the construction, proofs, manuscript, numerical checks and Lean formalization. Google Gemini reviewed the work and drafted revisions. Anthropic Claude reviewed earlier versions.

\end{document}